\documentclass[12pt]{article}
\usepackage{amsmath,amssymb,amsfonts,mathtools}
\usepackage[top=2cm,bottom=2cm,left=2.5cm,right=2cm]{geometry}
\usepackage{amsthm}
\usepackage{enumitem}
\usepackage{tikz-cd}
\usepackage[T1]{fontenc}
\usepackage{xcolor}
\usepackage[bottom]{footmisc}
\usepackage[affil-it]{authblk}
\usepackage[colorlinks=true,allcolors=blue]{hyperref}
\hypersetup{
  pdftitle={Counterexamples to comparison and localization in derivator K-theory},
  pdfauthor={Chen Chen and Zhenyu Sun},
  pdfsubject={MSC 2020: 19D06, 19C20, 19D50},
  pdfkeywords={derivator K-theory, algebraic K-theory, Dennis-Stein symbols, localization, square-zero extensions}
}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\F}{\mathbb F}
\newcommand{\A}{\mathcal A}
\newcommand{\C}{\mathcal C}
\newcommand{\D}{\mathbb D}
\newcommand{\E}{\mathcal E}
\newcommand{\Kd}{K^{\mathrm{der}}}
\newcommand{\id}{\mathrm{id}}
\newcommand{\T}{\mathbb T}
\newcommand{\Bq}{B_Q}
\newcommand{\ds}[2]{\langle #1,#2\rangle}
\DeclareMathOperator{\Perf}{Perf}
\DeclareMathOperator{\proj}{proj}
\DeclareMathOperator{\Fun}{Fun}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\St}{St}
\DeclareMathOperator{\fib}{fib}
\DeclareMathOperator{\coker}{coker}
\DeclareMathOperator{\diag}{diag}

\title{Counterexamples to comparison and localization\\in derivator $K$-theory}
\author{\href{https://orcid.org/0009-0002-1043-8375}{\textcolor{black}{Chen Chen}} and \href{https://orcid.org/0009-0009-6587-8221}{\textcolor{black}{Zhenyu Sun}}\thanks{Zhenyu Sun was primarily responsible for revising the manuscript.}}
\date{}

\begin{document}
\maketitle

\vspace{-1.6em}
\begin{abstract}
We disprove Maltsiniotis's comparison and localization conjectures for derivator $K$-theory. For any small stable $\infty$-category, based $2$-spheres in its space of objects and equivalences generate the comparison kernel on $K_2$. For a commutative local ring with square-zero maximal ideal $V$, this kernel is generated by Dennis--Stein symbols with both entries in $V$. We compute the kernel and quotient for split and nonsplit extensions. For the dual numbers over a field $k$ of characteristic two the kernel is the additive group $k/k^2$.

Let $B=\Z_{(p)}\oplus L$ be a split square-zero extension with $L$ free of finite rank $r$. Inverting $p$ gives a cokernel $\F_p^\times$ on derivator $K_2$, but the map on derivator $K_1$ from perfect complexes with $p$-power torsion homology to $\Perf B$ has kernel $\F_p^\times\oplus(\Q/\Z_{(p)})^{\binom r2}$. For $r\ge2$ no connecting homomorphism can give exactness at both terms.
\end{abstract}

\begingroup
\small
\tableofcontents
\endgroup

\section{Introduction}

How much of algebraic $K$-theory can one recover from the homotopy categories of coherent diagrams? For an exact category~$\E$, its bounded derived derivator records these categories for all finite direct shapes, together with restriction functors and their action on natural transformations. Maltsiniotis conjectured that comparison from Quillen $K$-theory of~$\E$ to the $K$-theory of this derivator is a homotopy equivalence. He also conjectured that an exact sequence of triangulated derivators induces a homotopy fibre sequence in $K$-theory~\cite[\S5, Conjs.~1 and~2]{Mal}.

Muro and Raptis proved that the two conjectures cannot both hold~\cite[Thm.~1.3]{MR}. Their examples distinguish Waldhausen $K$-theory from derivator $K$-theory in a more general setting~\cite[Thm.~1.2]{MR}. We give a counterexample to each of the original conjectures. A single calculation explains both failures. A class in $K_2$ can vanish under comparison even though its localization boundary survives in degree one.

Write $\rho_i\colon K_i\to\Kd_i$ for comparison. All rings are commutative with identity. For a ring $A$ we apply both theories to the stable $\infty$-category $\Perf A$ of perfect complexes. The split square-zero extension $S\oplus V$ of a commutative ring $S$ by an $S$-module $V$ has product $(a,u)(b,v)=(ab,av+bu)$. We use $d(r,s)$ for the Dennis--Stein symbol with the convention that $1-rs$ is a unit.

\begin{theorem}[Comparison]\label{thm:main}
Let $A$ be a commutative local ring with square-zero maximal ideal $V$ and residue field $k$. Comparison for the split exact category of finitely generated projective $A$-modules has kernel
\begin{equation*}
 \ker\rho_2(A)=\langle d(u,v)\mid u,v\in V\rangle\,.
\end{equation*}
Reduction to $k$ gives a natural exact sequence
\begin{equation*}
 0\longrightarrow V\otimes_k\Omega^1_{k/\Z}
 \longrightarrow\Kd_2(A)\longrightarrow K_2(k)\longrightarrow0\,.
\end{equation*}
This sequence splits as a sequence of abelian groups. For $A=k\oplus V$ the given section yields the identification
\begin{equation*}
 \Kd_2(A)\cong K_2(k)\oplus(V\otimes_k\Omega^1_{k/\Z})\,.
\end{equation*}
If $k=\F_q$ and $\dim_k V=r<\infty$, then
\begin{equation*}
 K_2(\F_q\oplus V)\cong\bigwedge\nolimits_{\F_q}^2 V
 \cong(\F_q,+)^{\binom r2}\,,\qquad \Kd_2(\F_q\oplus V)=0\,.
\end{equation*}
\end{theorem}

The action of $k$ on $V$ is canonical, since any two lifts of a scalar differ by an element annihilating $V$. All group identifications are additive. The direct sum associated to a ring section is natural for maps preserving that section.

The smallest example with nonzero kernel in the split finite-field family is $\F_2[x,y]/(x,y)^2$. Allowing nonsplit extensions gives a smaller example, $\Z/4$. Both have $K_2\cong\Z/2$ and $\Kd_2=0$. The ordinary group $K_2(\Z/4)$ also occurs in the incompatibility argument of~\cite[proof of Thm.~1.3]{MR}.

Degree two is the first possible failure of comparison. Maltsiniotis proved the degree-zero assertion~\cite[\S6]{Mal} and Muro the degree-one assertion~\cite[Thm.~A]{Mur}. Raptis proved that comparison for a pointed $\infty$-category with finite colimits is $2$-connected~\cite[Thm.~5.5]{Rap}. The examples show that this bound is sharp even for bounded derived derivators of split exact categories.

Our second counterexample comes from allowing denominators in the exterior square. Fix a prime $p$, let $O=\Z_{(p)}$ and let $L$ be a finite free $O$-module of rank $r$. Put
\begin{equation*}
 B=O\oplus L\,,\qquad R=B[1/p]\,,\qquad
 \A=\ker(\Perf B\longrightarrow\Perf R)\,.
\end{equation*}

For $r\ge2$, choose distinct members $x,y$ of an $O$-basis of $L$. Comparison kills $d(x,y/p^m)$ for every $m\ge1$, yet its ordinary boundary has order $p^m$ and retains that order under comparison. The question is whether a different boundary map could restore exactness.

\begin{theorem}[Localization]\label{thm:loc}
The sequence $\A\to\Perf B\to\Perf R$ induces an exact sequence of triangulated derivators. The map $\Kd_2(B)\to\Kd_2(R)$ is injective with cokernel $\F_p^\times$, whereas
\begin{equation*}
 \ker\bigl(\Kd_1(\A)\to\Kd_1(B)\bigr)=\Kd_1(\A)
 \cong \F_p^\times\oplus(\Q/O)^{\binom r2}\,.
\end{equation*}
A homomorphism $\delta$ making
\begin{equation}\label{eq:four}
 \Kd_2(B)\longrightarrow\Kd_2(R)
 \xrightarrow{\ \delta\ }\Kd_1(\A)\longrightarrow\Kd_1(B)
\end{equation}
exact at both middle terms exists if and only if $r\le1$.
\end{theorem}

The homotopy fibre sequence conjectured in~\cite[\S5]{Mal} would give such a homomorphism by taking homotopy groups of the loop spaces. For $r=2$ we have $B=O[x,y]/(x,y)^2$. The missing summand $\Q/O$ is generated by classes of multiplication by $1+x$ on $B/(p^m-y)$ for $m\ge1$. At $p=2$ the first map in~\eqref{eq:four} is an isomorphism, yet the kernel of the last map contains elements of every $2$-power order. For ranks zero and one the assertion concerns just the four terms displayed.

\paragraph{How the two computations fit together.}
A based $2$-sphere in the core $\C^\simeq$ of a stable $\infty$-category gives a class in $K_2(\C)$. Comparison kills it because only the fundamental groupoid of this space enters the first stage of the derivator construction. In Section~\ref{sec:comparison} we show that these spheres generate the entire kernel. Additivity along the truncation tower makes their classes vanish when $\C$ admits a bounded $t$-structure.

Section~\ref{sec:torus} realizes each symbol $d(r,s)$ with $rs=0$ by a torus of commuting chain automorphisms. The map is nullhomotopic on the wedge of the coordinate circles, so it factors up to homotopy through $S^2$. This already explains the counterexample over $\Z/4$ at the start of Section~\ref{sec:square}. For the reverse inclusion in the kernel formula, we start with an arbitrary based $2$-sphere in $(\Perf A)^\simeq$. When $V^2=0$, a change of basis lets us descend it to a subring with prime residue field.

Section~\ref{sec:coordinates} determines the relations among the resulting symbols. The dual numbers over $\F_2(t)$ illustrate the distinction between the kernel and the quotient. Both $d(\varepsilon,t\varepsilon)$ and $d(\varepsilon,t)$ are nonzero. Comparison kills the first and sends the second to $\varepsilon\otimes\mathrm d t$. Section~\ref{sec:localization} returns to the symbols with denominators and represents their boundaries by automorphisms of cyclic modules.

\section{The comparison map}\label{sec:comparison}

In the $S$-construction, comparison replaces each space of coherent flags by its fundamental groupoid before realization. We first justify this description and then determine its effect on~$K_2$.

\subsection{Flags and rectangles}

Let $\C$ be a small stable $\infty$-category. We write $h$ for the homotopy category and $(-)^\simeq$ for the maximal $\infty$-groupoid, or core. For a finite direct category~$I$ we set $\D_{\C}(I)=h\Fun(NI,\C)$. We use covariant diagrams, replacing $I$ by $I^{\mathrm{op}}$ in~\cite{Mal}. Thus the rectangles indexed by $[m]^{\mathrm{op}}\times[n]^{\mathrm{op}}$ in~\cite[\S4]{Mal} are covariant $[m]\times[n]$-diagrams with the usual simplicial operators in both variables. Both $I$ and the comma categories that compute Kan extensions have finite nerves.

These diagrams define a triangulated derivator in the sense of~\cite[\S2]{Mal}. Indeed, disjoint unions give products, evaluations detect isomorphisms, and finite limits and colimits give the pointwise Kan extensions. An arrow in a homotopy category has a representative, and a commutative square there lifts to a coherent square by choosing a homotopy between the composites. This gives fullness and essential surjectivity for the underlying arrow functor, also after any shift by~$I$ (cf.~\cite[Prop.~4.17]{Rap}).

For the extra adjunction in (Der~6), let $i$ be a sieve with complementary cosieve~$j'$. The right adjoint of extension by zero $i_*$ is
\begin{equation*}
  X\longmapsto i^*\fib\bigl(X\longrightarrow j'_*j'^*X\bigr)\,.
\end{equation*}
The fibre vanishes on~$j'$, hence lies in the image of~$i_*$. By adjunction every mapping space from $i_*Y$ to $j'_*j'^*X$ is contractible. This proves the formula, and passage to opposites gives the other adjunction. Stability identifies cartesian and cocartesian squares, as required by (Der~7).

Write $\Bq(\D)=|\diag NQ(\D)|$ for the realization in~\cite[\S4]{Mal}. Thus $\Kd(\C)=\Omega\Bq(\D_\C)$. For a ring~$A$ we use $K(A)$ and $\Kd(A)$ for the corresponding spaces of the stable $\infty$-category $\Perf A$ of perfect complexes of right $A$-modules. Subscripts denote homotopy groups. Let $S_n\C$ be the category of gap diagrams and put $X_n=(S_n\C)^\simeq$.

\begin{samepage}
\begin{proposition}\label{prop:comp}
There is a natural equivalence under which comparison is the map
\begin{equation}\label{eq:comp}
  \rho\colon K(\C)=\Omega|X_\bullet|
  \longrightarrow \Omega|\tau_{\leq 1}X_\bullet|
  \simeq \Kd(\C)\,,
\end{equation}
where truncation is taken in each simplicial degree. For a commutative local ring~$A$ and $\C=\Perf A$, this map agrees with the loop of Maltsiniotis's comparison for the split exact category $\proj A$ of finitely generated projectives.
\end{proposition}
\end{samepage}

\begin{proof}
An object of $S_N\C$ is specified by a flag $0=U_0\to U_1\to\cdots\to U_N$ together with its coherent cofibres $A_{ij}=U_j/U_i$ for $i\le j$. For $N=m+n+1$, restrict to the rectangle
\begin{equation*}
  (i,j)\longmapsto A_{i,m+1+j}\,,\qquad 0\le i\le m\,,\quad 0\le j\le n\,.
\end{equation*}
Its squares are bicartesian. Conversely, the first row and the first column of a bicartesian rectangle have the respective forms
\begin{equation*}
  U_{m+1}\to\cdots\to U_N\,,\qquad
  U_{m+1}\to U_{m+1}/U_1\to\cdots\to U_{m+1}/U_m\,.
\end{equation*}
Taking fibres of the maps from the initial corner down the column recovers the flag up to $U_{m+1}$. This flag and the row concatenate at $U_{m+1}$ with a contractible space of choices, since the inclusion $\Delta^{m+1}\amalg_{\Delta^0}\Delta^n\hookrightarrow\Delta^N$ is inner anodyne. The union of the row and column is a full subposet. A bicartesian rectangle is the left Kan extension from this subposet, since its $(i,j)$-entry is the pushout of $U_{m+1}/U_i\leftarrow U_{m+1}\to U_{m+1+j}$. Conversely, these pushouts make every subsquare bicartesian by pasting. The fibre and cofibre constructions are inverse by stability, and left Kan extension along the inclusion is fully faithful. This gives an equivalence on mapping spaces as well as on objects. The same argument in an exact category uses kernels of admissible epimorphisms down the columns and cokernels of admissible monomorphisms along the rows.

Restriction is natural in both indices by ordinal sum. The groupoid of isomorphisms in the homotopy category of coherent rectangles is precisely the fundamental groupoid of their core. Its nerve therefore models $\tau_{\leq 1}X_{m+n+1}$. On the diagonal of the two rectangle indices we obtain the subdivision $[n]\mapsto[n]\star[n]$ with both blocks in increasing order. This subdivision preserves realization~\cite[Thm.~1.4 and \S3.1]{Sai}. Applying this in each nerve degree and using the agreement of diagonal and iterated realizations gives~\eqref{eq:comp}.

For the last assertion put $\E=\proj A$. Inclusion in degree zero induces $K(\E)\simeq K(\Perf A)$ by Gillet--Waldhausen~\cite[Thm.~1.8]{SW}, since the bounded derived $\infty$-category of~$\E$ is $\Perf A$. On each finite direct shape the corresponding functor is
\begin{equation}\label{eq:diagram}
  D^b(\Fun(I,\E))\longrightarrow h\Fun(NI,\Perf A)\,.
\end{equation}
It sends a bounded complex of strict diagrams to the associated diagram of perfect complexes. The exact structure on the left is pointwise. A bounded complex acyclic at every vertex has projective cycles there, by splitting successively from the lowest degree. The cycles therefore belong to $\Fun(I,\E)$, and pointwise acyclicity agrees with acyclicity in this exact category. For a chain map $f\colon X\to Y$, the canonical nullhomotopy of $X\to Y\to\operatorname{Cone}(f)$ is natural in $f$. It gives a coherent square with fourth vertex zero, which is a pushout at each vertex. Thus~\eqref{eq:diagram} is well defined and exact.

For a vertex~$i$, the left adjoint $i_!$ of evaluation sends $M$ to the diagram with value $\bigoplus_{I(i,j)}M$ at~$j$. Both functors are exact on strict diagrams, so their adjunction descends to the left side of~\eqref{eq:diagram} and agrees with the Kan extension adjunction on the right. In either category,
\begin{equation}\label{eq:generators}
  \Hom(i_!A[r],Y)=H_r(Y_i)\,.
\end{equation}
Here and below we use homological grading. The $i_!A$ generate both sides under finite sums, shifts and cones. To see this, order the vertices from sources to sinks and at each vertex replace $Y$ by the cofibre of $i_!Y_i\to Y$. This kills the value at~$i$ and preserves all earlier zero values. Each $Y_i$ is built from~$A$ because finite projectives over a local ring are free. The process ends at zero. Formula~\eqref{eq:generators} now gives full faithfulness by the long exact sequences in the first variable, and the same generators give essential surjectivity.

The equivalences~\eqref{eq:diagram} commute with restriction. They take degree-zero exact rectangles to coherent bicartesian rectangles. Thus the functor $Q(\E)\to Q(\D_{\E})$ of~\cite[\S5]{Mal}, with $\D_{\E}$ the bounded derived derivator, becomes inclusion of flags in degree zero followed by levelwise truncation.
\end{proof}

\subsection{The kernel in degree two}

We use a reduced model with $X_0=*$. In a bisimplicial set model we can collapse the totally degenerate copy of the contractible space $X_0$ in every degree. These inclusions are cofibrations, so the collapse is a levelwise equivalence. Traversing the edge of $|X_\bullet|$ indexed by an object defines a map $j\colon X_1\simeq\C^\simeq\to K(\C)$. Write $j_P$ for the restriction to the component of $P$, followed by concatenation with the reversed loop $j(P)^{-1}$. The backtracking contraction at $P$ supplies the basepoint path to zero. Loop concatenation and the operation induced by direct sum agree up to homotopy by interchange and the common unit. The composite $\rho j$ factors through $\tau_{\leq1}X_1$, so every sphere of dimension at least two in this first stage maps to zero under comparison. In degree two these spheres account for the entire kernel.

\begin{theorem}\label{thm:kernel}
For every small stable $\infty$-category~$\C$ the sequence
\begin{equation}\label{eq:kernel}
  \bigoplus_{[P]\in\pi_0\C^\simeq}\pi_2(\C^\simeq,P)
  \xrightarrow{\ \sum (j_P)_*\ } K_2(\C)
  \xrightarrow{\ \rho_2\ }\Kd_2(\C)\longrightarrow 0
\end{equation}
is exact, with one representative for each equivalence class. The maps $\rho_0$ and $\rho_1$ are isomorphisms.
\end{theorem}

\begin{proof}
We refine the connectivity argument of~\cite[\S5.3, Thm.~5.5]{Rap}. Put $Y_n=\tau_{\leq1}X_n$, with $Y_0=*$. Realize the inner direction of the bisimplicial sets. Degeneracies are inclusions of subcomplexes, so fat realization $\|{-}\|$ agrees up to homotopy with ordinary realization~\cite[Prop.~A.1(iv)]{Seg}.

Forget the degeneracies and factor $X_\bullet\to Y_\bullet$ through the semisimplicial space
\begin{equation*}
 W_n=\begin{cases}
       Y_n & n\le 1\,,\\
       X_n & n\ge 2\,.
      \end{cases}
\end{equation*}
The faces from degree two are followed by $X_1\to Y_1$. In every degree $W_n\to Y_n$ is at least $(4-n)$-connected, since each $X_n\to Y_n$ is $2$-connected. Thus $\|W_\bullet\|\to\|Y_\bullet\|$ is $4$-connected by~\cite[Lemma~2.4]{ERW}. In particular it induces an isomorphism on~$\pi_3$.

It remains to change the space of edges from $X_1$ to~$Y_1$. Write $F_1$ for the first skeleton of fat realization. The square
\begin{equation*}
 \begin{tikzcd}[column sep=large]
 F_1X \arrow[r]\arrow[d] & F_1Y \arrow[d]\\
 \|X_\bullet\|\arrow[r] & \|W_\bullet\|
 \end{tikzcd}
\end{equation*}
is a pushout since all higher simplices are unchanged. It is a homotopy pushout since the left inclusion is a cofibration. Now $F_1X=(X_1\times[0,1])/(X_1\times\{0,1\})$, with both ends collapsed to the same point, and likewise for~$Y$. In other words, $F_1X=\Sigma(X_1)_+$, the reduced suspension after adjoining a disjoint basepoint. We may therefore replace $Y_1$ by a relative CW model under $X_1$ in this homotopy pushout. On each component attach $3$-cells along representatives of $\pi_2$, then cells of dimension at least four to kill the remaining higher homotopy groups. The resulting space maps by a weak equivalence to the $1$-type~$Y_1$.

Each relative cell contributes a cell one dimension higher in the pushout. Thus the map out of $\|X_\bullet\|$ is $3$-connected. Its kernel on $\pi_3$ is generated by the attaching maps of the $4$-cells and their $\pi_1$-translates, by cellular approximation and relative Hurewicz on universal covers. The action is trivial because $|X_\bullet|$ is a connected $H$-space under direct sum.

For $\alpha\colon(S^2,*)\to(X_1,P)$ the attaching map on $\partial(D^3\times[0,1])$ is constant on both end discs. Collapsing the discs separately gives a map of degree $\pm1$ to the unreduced suspension of $S^2$. After passage to ordinary realization the meridian at $s$ traces $j(\alpha(s))$. Move the terminal pole along $j(P)^{-1}$, appending this path to each meridian and fixing the initial pole. The base meridian now contracts by backtracking. Extend this contraction over the sphere by homotopy extension, fixing both poles. Collapsing the resulting constant meridian gives the based adjoint of $j_P\alpha$ up to orientation. Looping proves~\eqref{eq:kernel} and the two lower-degree assertions.
\end{proof}

We will use additivity for families. Given a family of cofibre sequences $L\to M\to N$ parametrized by a space~$T$, its map into $X_2$ supplies a homotopy $j(M)\simeq j(L)+j(N)$ of maps $T\to K(\C)$ by traversing the three edges of the simplex. In particular $j(M[1])\simeq-j(M)$, by applying this to $M\to0\to M[1]$.

\begin{corollary}\label{cor:heart}
If $\C$ admits a bounded $t$-structure, then $\rho_2$ is an isomorphism.
\end{corollary}

\begin{proof}
On the component of any fixed object~$P$, the functorial truncation tower has a common finite range. Additivity expresses $j$ there as the sum of the maps obtained from its shifted homology objects. Each such map factors through the core of the heart, a $1$-type because the heart is an ordinary category. The first map in~\eqref{eq:kernel} is therefore zero.
\end{proof}

This answers the degree-two part of B.~Antieau's question in~\cite[Rem.~5.8]{Rap} for the ordinary derivator ($n=1$). For $n\ge2$ the degree-two assertion already follows from~\cite[Thm.~5.5]{Rap}. For bounded derived categories of abelian categories this case also follows from Garkusha's splitting~\cite[Thm.~7.1]{Gar} and Raptis's connectivity theorem. We use the corollary for fields and discrete valuation rings, where finite projective resolutions of finitely generated modules ensure that truncations preserve perfect complexes.

\section{A torus of chain automorphisms}\label{sec:torus}

We now construct spheres of the kind occurring in~\eqref{eq:kernel}. A map out of a torus can be null on both coordinate circles without being null on the torus. We construct such a map using chain automorphisms that are homotopic to the identity but act nontrivially on the graded pieces.

We use the convention $1-rs$ for the Dennis--Stein symbol $d(r,s)=\ds{r}{s}$ of~\cite[III, Def.~5.11]{Wei}. We write $K_2$ additively except when identifying it with a central subgroup of the Steinberg group.

\begin{proposition}\label{prop:zero}
Let $A$ be a commutative local ring. If $r,s\in A$ satisfy $rs=0$, then $d(r,s)$ is in the image of $(j_P)_*$ for the two-term complex $P$ with differential $\diag(r,1)$. In particular
\begin{equation*}
  \rho_2\bigl(d(r,s)\bigr)=0\,.
\end{equation*}
\end{proposition}

\begin{proof}
In degrees $1$ and $0$ take the complex
\begin{equation*}
  P=(A^2\xrightarrow{\ D\ } A^2)\,,\qquad D=\diag(r,1)\,.
\end{equation*}
The summand with differential~$1$ is contractible. It provides a second coordinate for the homotopies $h=E_{21}$ and $\ell=sE_{12}$ from $P_0$ to $P_1$, where the matrix units act on columns. The chain maps $F=1+Dh+hD$ and $G=1+D\ell+\ell D$ are given by
\begin{equation}\label{eq:torus}
 \begin{array}{c@{\quad}cc}
      & F & G\\ \hline
 \rule{0pt}{2.7ex} P_0 & 1+E_{21} & 1\\[2pt]
 P_1 & 1+rE_{21} & 1+sE_{12}
 \end{array}
 \qquad\qquad
 \begin{tikzcd}[column sep=large,row sep=1.55em]
 P\arrow[r,"F"]\arrow[d,"G"'] & P\arrow[d,"G"]\\
 P\arrow[r,"F"'] & P
 \end{tikzcd}
\end{equation}
They are automorphisms and commute strictly, since both products of the off-diagonal terms on~$P_1$ vanish. Their action defines a map $\T^2=B\Z^2\to(\Perf A)^\simeq$ based at~$P$. The torus is a parameter space for a family of objects, so no infinite diagram shape is needed in the derivator.

The homotopies $h,\ell$ contract the restriction to the two coordinate circles. By homotopy extension, the map factors up to homotopy through
\begin{equation*}
  \T^2\longrightarrow\T^2/(S^1\vee S^1)\cong S^2
  \xrightarrow{\ \alpha\ }(\Perf A)^\simeq\,.
\end{equation*}
Let $z=(j_P)_*[\alpha]$. By Theorem~\ref{thm:kernel}, $\rho_2(z)=0$. We identify $z$ up to sign.

For $i=0,1$ let $M_i$ denote $P_i$ placed in degree zero with the action in~\eqref{eq:torus}. The equivariant cofibre sequence $M_0\to P\to M_1[1]$ gives
\begin{equation*}
  j(P)\simeq j(M_0)-j(M_1)
\end{equation*}
as families over the torus. The base complex has $[P]=[A^2]-[A^2]=0$ in $K_0(A)$. Translating the family by $-j(P)$ therefore leaves its free homotopy class unchanged. We may translate both $j(M_i)$ by the negative of the point $j(A^2)$ to the zero component $K(A)_0$, since these translations cancel in the difference. The translated first term is null since it factors through a circle labelled by an elementary matrix. The second is the torus of the commuting elementary matrices
\begin{equation*}
 a=1+rE_{21}\,,\qquad b=1+sE_{12}\,.
\end{equation*}

To recover a homotopy class from this torus, pass to the universal cover of $K(A)_0$. The translated maps from $B\GL_n(A)$ stabilize to the plus construction $B\GL(A)\to K(A)_0\simeq B\GL(A)^+$. Indeed, finitely generated projectives over~$A$ are free, and group completion identifies the map on these objects with the map induced by~$j$~\cite[Def.~1.7 and Thm.~1.8]{ABG}, \cite[IV, Thm.~4.9 and Cor.~4.11.1]{Wei}. Write $E(A)$ for the stable elementary group. Pulling the universal cover back along the plus map gives $BE(A)$, and the lifted map is a homology equivalence by acyclicity of the plus map. Hurewicz on the cover therefore gives the identification
\begin{equation}\label{eq:hurewicz}
 K_2(A)\cong H_2(E(A),\Z)\cong\ker\bigl(\St(A)\longrightarrow E(A)\bigr)
\end{equation}
of~\cite[III, Thm.~5.5 and IV, Cor.~1.7.1]{Wei}. Both the translated sphere pulled back to the torus and the elementary torus lift to this cover. For the former this follows from simple connectivity of the sphere, and for the latter from $a,b\in E(A)$. Deck transformations act trivially on $\pi_2$ and hence on $H_2$ of the cover, since $K(A)_0$ is an $H$-space. The homology class of each lifted map is therefore independent of the choice of lift. Inversion acts by $-1$ on these groups. The quotient to $S^2$ has degree one, so in~\eqref{eq:hurewicz} the class $z$ is the negative of the image of the bar cycle $[a\mid b]-[b\mid a]$, with orientation in the order $F,G$. This also shows independence of the chosen contractions.

The universal central extension sends the cycle to the commutator of lifts $\tilde a=x_{21}(r)$ and $\tilde b=x_{12}(s)$, up to the convention for transgression. Indeed, the factor set of a section $\sigma$ is $\sigma(g)\sigma(h)\sigma(gh)^{-1}$. Evaluating on the cycle cancels the two factors involving $ab=ba$ and gives $[\tilde a,\tilde b]$, where $[g,h]=ghg^{-1}h^{-1}$. Since $1-rs=1$, the word in~\cite[III, Def.~5.11]{Wei} with $i=2$, $j=1$ becomes
\begin{equation*}
 d(r,s)=x_{12}(-s)x_{21}(-r)x_{12}(s)x_{21}(r)
 =\tilde b^{-1}\tilde a^{-1}\tilde b\tilde a=[\tilde a,\tilde b]^{-1}\,.
\end{equation*}
The last equality uses centrality. Thus $z=\pm d(r,s)$, proving the assertion.
\end{proof}

\section{Square-zero extensions}\label{sec:square}

Let $A$ be a commutative local ring, $I\subset A$ an ideal with $I^2=0$, and $S=A/I$. We will compare two subgroups of $K_2(A)$, the kernel of reduction and the subgroup generated by symbols with both entries in~$I$.
\begin{equation*}
 N=\ker\bigl(K_2(A)\to K_2(S)\bigr)\,,\qquad
 H=\bigl\langle d(u,v)\mid u,v\in I\bigr\rangle\,.
\end{equation*}
Proposition~\ref{prop:zero} gives $H\subseteq\ker\rho_2$. We first give a sufficient condition for $H=N$, then show that $H$ is the full comparison kernel whenever $S$ is a field.

\subsection{Reduction to the residue ring}

We use the absolute Dennis--Stein presentation~\cite[III, Thm.~5.11.1(a)]{Wei}. The generators are $d(r,s)$ with $1-rs$ a unit. The relations, whenever the symbols are defined, are
\begin{equation}\label{eq:ds}
 \begin{aligned}
 d(r,s)&=-d(s,r)\,,\\
 d(r,s)+d(r,t)&=d(r,s+t-rst)\,,\\
 d(r,st)&=d(rs,t)+d(tr,s)\,.
 \end{aligned}
\end{equation}
In particular, $d(r,0)=0$ and $d(r,1)=0$ whenever defined.

\paragraph{The counterexample over $\Z/4$.}
Here is a direct calculation of the group in~\cite[III, Ex.~5.13]{Wei}. The only possibly nonzero symbols are $d(2,2)$, $d(2,3)$ and $d(3,2)$. The sum relation with $(r,s,t)=(2,1,2)$ gives $d(2,3)=d(2,2)$, and skew symmetry gives $2d(2,2)=0$.

For $a\in\Z/4$ write $a=\bar a+2\beta(a)$ in binary, with both digits viewed in $\F_2$. The rule $d(r,s)\mapsto\beta(r)\beta(s)$ respects~\eqref{eq:ds}. Indeed, skew symmetry holds in $\F_2$. In the sum relation only $r=2,3$ need checking. For $r=2$ the term $2st$ cancels the carry from the low digits of $s+t$. For $r=3$ both $s$ and $t$ must be even, so the correction vanishes and there is no carry. The product relation follows from
\begin{equation*}
 \beta(st)=\bar s\,\beta(t)+\bar t\,\beta(s)\,,
\end{equation*}
since each of the three resulting terms occurs twice in the cyclic sum. Thus $d(2,2)$ generates $K_2(\Z/4)\cong\Z/2$. Proposition~\ref{prop:zero} kills this generator under comparison, and Theorem~\ref{thm:kernel} gives $\Kd_2(\Z/4)=0$.

\paragraph{Symbols with one entry in the ideal.}
Write $\Omega^1_S$ for the module of K\"ahler differentials over~$\Z$. For a split extension the following form will compute $N/H$ and detect exterior products in~$I$.

\begin{lemma}\label{lem:detect}
For any commutative local ring $A$ there is a homomorphism
\begin{equation}\label{eq:forms}
 L_A\colon K_2(A)\longrightarrow\Omega^2_A=\bigwedge\nolimits_A^2\Omega^1_A\,,
 \qquad d(r,s)\longmapsto\frac{\mathrm d r\wedge\mathrm d s}{1-rs}\,.
\end{equation}
For $A=S\oplus I$ and $a,b\in S$, $u,v\in I$, the components of $L_A d(a+u,b+v)$ modulo $I$ in $I\otimes_S\Omega^1_S$ and $\bigwedge_S^2 I$ are, respectively,
\begin{equation}\label{eq:components}
 \frac{u\otimes\mathrm d b-v\otimes\mathrm d a}{1-ab}
 \qquad\text{and}\qquad \frac{u\wedge v}{1-ab}\,.
\end{equation}
\end{lemma}

\begin{proof}
Skew symmetry is immediate. For the second relation in~\eqref{eq:ds} use
\begin{equation*}
 \mathrm d r\wedge\mathrm d(s+t-rst)
 =(1-rt)\,\mathrm d r\wedge\mathrm d s
 +(1-rs)\,\mathrm d r\wedge\mathrm d t
\end{equation*}
and $1-r(s+t-rst)=(1-rs)(1-rt)$. In the third relation the denominators are all $1-rst$, and
\begin{equation*}
 \mathrm d(rs)\wedge\mathrm d t+\mathrm d(tr)\wedge\mathrm d s
 =\mathrm d r\wedge\mathrm d(st)
\end{equation*}
by the product rule. For the split extension, a derivation into an $S$-module is specified freely by a derivation on $S$ and an $S$-linear map out of $I$. Hence
\begin{equation*}
 \Omega^1_A\otimes_A S\cong I\oplus\Omega^1_S\,,
 \qquad \mathrm d(a+u)\longmapsto (u,\mathrm d a)\,.
\end{equation*}
Taking the exterior square gives~\eqref{eq:components}, with the $I$-factor first in the mixed component. The component in $\Omega^2_S$ is the form associated to the reduced symbol.
\end{proof}

\begin{lemma}\label{lem:reduction}
Reduction induces a surjection $K_2(A)\to K_2(S)$. There is a natural surjection
\begin{equation}\label{eq:omega}
 I\otimes_S\Omega^1_S\longrightarrow N/H\,,\qquad
 u\otimes \mathrm d b\longmapsto d(u,\tilde b)\bmod H\,,
\end{equation}
where $\tilde b$ is any lift of $b\in S$. If the ring extension splits, this map is an isomorphism. If $\Omega^1_S=0$ and $\rho_2$ is an isomorphism for~$S$, then
\begin{equation*}
 \ker\rho_2(A)=N=H\,,\qquad \Kd_2(A)\xrightarrow{\ \sim\ }\Kd_2(S)\cong K_2(S)\,.
\end{equation*}
\end{lemma}

\begin{proof}
Units lift modulo~$I$. Hence every generator and every instance of a relation over~$S$ lifts to~$A$. Modulo symbols having at least one entry in~$I$, the lift of a generator is independent of the choices, since
\begin{equation*}
 d(a,b+i)-d(a,b)=d\bigl(a,(1-ab)^{-1}i\bigr)\qquad (i\in I)
\end{equation*}
and the first entry is handled by skew symmetry. Thus the quotient by these symbols has the presentation of $K_2(S)$, proving surjectivity and identifying generators of~$N$.

For fixed $u\in I$, the preceding identity shows that $d(u,\tilde b)\bmod H$ depends only on~$b$. It is additive in $b$ since the correction term $-u\tilde b\tilde c$ in~\eqref{eq:ds} lies in~$I$. It is additive in $u$ even before taking the quotient, by skew symmetry and $I^2=0$. Give $\Hom_\Z(I,N/H)$ its $S$-module structure by $(a f)(u)=f(au)$. The last relation in~\eqref{eq:ds} says precisely that
\begin{equation*}
 b\longmapsto \bigl(u\longmapsto d(u,\tilde b)\bmod H\bigr)
\end{equation*}
is a derivation. The universal property of differentials and tensor--Hom adjunction give~\eqref{eq:omega}, which is onto by the description of~$N$.

If $A=S\oplus I$, the mixed component of~\eqref{eq:components} vanishes on $H$ and takes $d(u,b)$ to $u\otimes\mathrm d b$. Its restriction to $N$ therefore induces a left inverse to the surjection~\eqref{eq:omega}. Compare the relative calculation in~\cite[III, Ex.~5.14]{Wei}.

If $\Omega^1_S=0$, then $N=H$ and $\rho_2(A)$ factors through $K_2(S)$. The resulting map $K_2(S)\to\Kd_2(A)$ is onto by Theorem~\ref{thm:kernel}. Its composite with reduction is $\rho_2(S)$ by naturality. If this composite is an isomorphism, both maps are isomorphisms.
\end{proof}

\subsection{Descent to the prime field}

Suppose that the maximal ideal of $A$ has square zero. The residue field can have nonzero differentials. The key observation is that a perfect complex together with a single loop of self-equivalences descends to a subring whose residue field is the prime field.

\begin{samepage}
\begin{theorem}\label{thm:field}
Let $A$ be a commutative local ring with maximal ideal~$V$ and residue field~$k$. If $V^2=0$, then
\begin{equation*}
 \ker\rho_2(A)=\bigl\langle d(u,v)\mid u,v\in V\bigr\rangle\,.
\end{equation*}
A choice of splitting $A=k\oplus V$ gives an isomorphism
\begin{equation}\label{eq:field}
 \Kd_2(A)\cong K_2(k)\oplus\bigl(V\otimes_k\Omega^1_k\bigr)\,.
\end{equation}
This is natural for maps preserving the chosen splittings. The image of $d(u,a)$ for $u\in V$ and $a\in k$ is $(0,u\otimes\mathrm d a)$.
\end{theorem}
\end{samepage}

\begin{proof}
By Theorem~\ref{thm:kernel}, it suffices to place the image of each $(j_P)_*$ in~$H$. Represent $P$ by a bounded complex of finite free $A$-modules. A unit entry in a differential can be isolated by row and column operations. The two adjacent differentials then vanish on the corresponding summand by the chain condition, so the summand $A\xrightarrow{1}A$ splits off. Iterating, we may assume that the entries of the differential $D$ all lie in~$V$.

Changing $P$ by an equivalence transports based spheres and preserves their translated $K$-classes, since the zero component is a simple space. A sphere at $P$ represents an element of
\begin{equation*}
 \pi_2((\Perf A)^\simeq,P)
 \cong\pi_1\bigl(\operatorname{Map}(P,P),\id_P\bigr)
 \cong\Hom_{h\Perf A}(P[1],P)\,.
\end{equation*}
Indeed, the self-equivalences form a union of components of the mapping space, and translation by $-\id_P$ changes the basepoint to zero. Since $P$ is bounded and free in each degree, its ordinary Hom complex computes derived morphisms. A representative is therefore a degree-one matrix $s$ satisfying $Ds+sD=0$. The differential already reduces to zero over~$k$. We need a basis in which the reduction $s_0$ of~$s$ has entries in the prime field.

On the graded space $P\otimes_A k$, the operator $s_0$ is nilpotent by boundedness. There is a homogeneous basis in which its entries are all $0$ or~$1$. For a nonzero graded space, choose a homogeneous $e$ with $s_0^\ell e\ne0$ and $s_0^{\ell+1}=0$. For $i=\deg e$, choose a linear functional $f$ in degree $i+\ell$ taking $s_0^\ell e$ to~$1$. A projection onto the chain generated by $e$ is given in degree $i+j$, $0\le j\le\ell$, by
\begin{equation*}
 w\longmapsto f(s_0^{\ell-j}w)\,s_0^j e\,,
\end{equation*}
and is zero elsewhere. It commutes with $s_0$, including at the lower endpoint since $s_0^{\ell+1}=0$. Repeating the argument on the kernel of the projection gives the required basis.

Lift the change of basis in each degree to~$A$. Any matrix lift is invertible since its determinant is a unit. Let $k_0\subseteq k$ be the prime field, and put
\begin{equation*}
 A_0=\{a\in A\mid a\bmod V\in k_0\}\,.
\end{equation*}
This is a local subring with maximal ideal $V$ and residue field~$k_0$, since the inverse of an element with nonzero residue in $k_0$ also lies in~$A_0$. Both $D$ and $s$ now have entries in~$A_0$. The equations $D^2=0$ and $Ds+sD=0$ hold there because $A_0\to A$ is injective. On bounded free complexes, derived extension of scalars is computed term by term. It takes this pair of matrices back to $(D,s)$, so it recovers the homotopy class of the sphere under the natural mapping-space identification above. No flatness of $A$ over $A_0$ is needed.

Consequently its image under $(j_P)_*$ comes from a class in $\ker\rho_2(A_0)$ by naturality. As $\Omega^1_{k_0}=0$, Corollary~\ref{cor:heart} and Lemma~\ref{lem:reduction} put that class in the subgroup generated by $d(w,w')$ for $w,w'\in V$. Its image belongs to~$H$, as desired. In the split case the augmentation exhibits a summand $K_2(k)$, and~\eqref{eq:omega} identifies the remaining quotient $N/H$ with $V\otimes_k\Omega^1_k$.
\end{proof}

For example, take $k=\Q(t)$ and $V=k\varepsilon$. Then $d(\varepsilon,t)$ survives comparison since it maps to $\varepsilon\otimes\mathrm d t\ne0$. The augmentation kills this symbol, so in general its kernel can be strictly larger than the comparison kernel.

\subsection{The relative group and the quotient}

We now know that comparison removes exactly $H$ from the filtration $H\subseteq N\subseteq K_2(A)$. Reduction identifies the top quotient with $K_2(k)$. To identify $N/H$ when $A\to k$ has no section, we use the relative group $K_2(A,V)=\pi_2\fib(K(A)\to K(k))$. Its map to $N$ is surjective, but injectivity requires control of the boundary from $K_3(k)$.

\begin{proposition}\label{prop:rel}
Let $A,V,k$ be as in Theorem~\ref{thm:field}. The relative group $K_2(A,V)$ maps isomorphically to $N$. There is a natural short exact sequence
\begin{equation}\label{eq:rest}
 0\longrightarrow V\otimes_k\Omega^1_k
 \xrightarrow{\ \iota\ }\Kd_2(A)\longrightarrow K_2(k)\longrightarrow 0\,,
 \qquad
 \iota(u\otimes\mathrm d b)=\rho_2 d(u,\tilde b)\,.
\end{equation}
The sequence splits as a sequence of abelian groups. The splitting may depend on choices.
\end{proposition}

\begin{proof}
If $A$ and $k$ have the same characteristic, $A$ contains the prime field. In characteristic zero every nonzero integer is a unit. The extension of the prime field to $k$ is formally smooth~\cite[Tag 0321]{Stacks}, so the identity of $k$ lifts through $A\to k$. The section makes $K_3(A)\to K_3(k)$ surjective. The relative assertion follows from the long exact sequence, and~\eqref{eq:field} supplies the splitting.

It remains to consider $\operatorname{char} k=p>0$ with $p\ne0$ in $A$. Since $pV=0$, the relative group $G=K_2(A,V)$ is killed by $p$. Indeed, the relative Dennis--Stein presentation~\cite[III, Thm.~5.11.1(b)]{Wei} uses symbols with at least one entry in $V$, subject to~\eqref{eq:ds} for relative symbols, with the product relation imposed when at least one factor $r,s,t$ lies in $V$. By skew symmetry we may use generators $d(u,r)$ with $u\in V$, which are additive in $u$. This presentation computes the homotopy-fibre group, and the map to $K_2(A)$ sends each symbol to its absolute counterpart~\cite[III, \S5.7 and IV, \S1.11.1]{Wei}.

Consider the relative sequence
\begin{equation*}
 K_3(A)\longrightarrow K_3(k)\xrightarrow{\ \partial\ }G
 \longrightarrow K_2(A)\longrightarrow K_2(k)\longrightarrow0\,,
\end{equation*}
where surjectivity on the right follows from Lemma~\ref{lem:reduction}. Units of $k$ lift to units of $A$. Thus products of three unit classes lift to $K_3(A)$, so $\partial$ vanishes on the image of Milnor $K_3^M(k)$. The cokernel of $K_3^M(k)\to K_3(k)$ is $p$-divisible by~\cite[VI, Thm.~4.7(c)]{Wei}. The boundary therefore factors through a $p$-divisible group with target killed by $p$, so $\partial=0$. Exactness now identifies $G$ with $N$.

We can now use the relative presentation on $N$. The rule $d(u,r)\mapsto u\otimes\mathrm d\bar r$ for $u\in V$, with the opposite sign for reversed entries, kills $H$. It respects the sum relation since its correction has zero residue if the first entry is in $V$, and it uses additivity in $V$ when the other two entries are in $V$. The product relation can be written cyclically as
\begin{equation*}
 d(r,st)+d(s,tr)+d(t,rs)=0\,.
\end{equation*}
Rotating an ideal entry into the first position reduces this to the Leibniz rule. Thus we have an inverse to~\eqref{eq:omega} for $S=k$. Taking the quotient by $H$ and using Theorem~\ref{thm:field} gives~\eqref{eq:rest}.

Finally, $K_2(k)$ has no $p$-torsion~\cite[VI, Thm.~4.7(b)]{Wei}. If $pz\in N$ for $z\in K_2(A)$, the reduction of $z$ must therefore vanish. Thus $N\cap pK_2(A)=pN=0$. Choose an $\F_p$-linear retraction of $N\hookrightarrow K_2(A)/pK_2(A)$. Its composite with reduction modulo $p$ splits off $N$ in $K_2(A)$, and quotienting by $H$ gives the claimed group splitting.
\end{proof}

\paragraph{Dependence on the coefficient field.}
Even for a split ring, there is no choice of splitting of~\eqref{eq:rest} natural for all local ring maps. Take $k=\Q(x,y)$ and $A=k[\varepsilon]/(\varepsilon^2)$. The automorphism
\begin{equation*}
 \alpha(a+b\varepsilon)=a+(b+\partial_x a)\varepsilon
\end{equation*}
induces the identity on the residue field $k$ and on the ideal $V=k\varepsilon$, so it fixes both ends of~\eqref{eq:rest}. By~\eqref{eq:components} it moves the constant lift of $d(x,y)$ by
$\iota(\varepsilon\otimes\mathrm d y/(1-xy))\ne0$. Since any two lifts differ by a fixed element of the left term, no lift of this class is fixed by $\alpha$.

\section{Computing the comparison kernel}\label{sec:coordinates}

Let $A$ have square-zero maximal ideal $V$ and residue field $k$, and put $H=\ker\rho_2(A)$ as in Theorem~\ref{thm:field}. Which symbols $d(u,v)$ are independent? In a split extension, a differential form detects the exterior product of two ideal elements. The remaining question is what happens on a line, where $u\wedge au=0$ but $d(u,au)$ can be nonzero. In a nonsplit extension the integer $p=\operatorname{char} k$ singles out a line in $V$, and we must also account for its interaction with every other line.

\subsection{Split extensions and the diagonal in characteristic two}

For ordinary $K_2$, Dennis and Stein discuss finite-dimensional split extensions over perfect fields of positive characteristic~\cite[\S13, p.~255]{DS}. The decomposition of Dennis and Krusemeyer~\cite[Prop.~2.10 and Thm.~3.1]{DK} separates the contributions of individual summands and of pairs of summands. For the dual numbers in characteristic two, van der Kallen and Stienstra~\cite[Cor.~4.4 and its proof]{KS} detect the extra term by a differential form. We use it to describe the comparison kernel functorially in $V$.

Let $A=k\oplus V$. On $N$ the mixed component of~\eqref{eq:components} computes comparison, with values in $V\otimes_k\Omega^1_k$. The exterior component restricts to a surjection $\lambda\colon H\to\bigwedge_k^2 V$ since $\lambda d(u,v)=u\wedge v$. To detect its kernel we will need the form $L_A$ before reduction modulo $V$.

\begin{theorem}\label{thm:tensor}
For any field $k$ and $k$-vector space $V$, the symbol map induces a natural isomorphism of additive groups
\begin{equation}\label{eq:tensor}
 T_k(V):=\frac{V\otimes_k V}{\langle v\otimes v\mid v\in V\rangle_{\Z}}
 \xrightarrow{\ \sim\ } \ker\rho_2(k\oplus V)\,,\qquad
 [u\otimes v]\longmapsto d(u,v)\,.
\end{equation}
The denominator is the \emph{additive} subgroup generated by the displayed tensors. Naturality here holds for all ring homomorphisms between such extensions, since the induced map of ideals is semilinear over the map of residue fields. If $2$ is invertible in $k$, the quotient is $\bigwedge_k^2 V$. In characteristic two there is a natural exact sequence
\begin{equation}\label{eq:diagonal}
 0\longrightarrow D_k\otimes_k V
 \xrightarrow{\ \delta\ } H
 \xrightarrow{\ \lambda\ }\bigwedge\nolimits_k^2 V\longrightarrow 0\,,
 \qquad \delta(\bar a\otimes v)=d(v,av)\,,
\end{equation}
where $D_k=k/k^2$ is the additive quotient with right action $\bar a\cdot b=\overline{ab^2}$ and $\lambda$ is the exterior component in~\eqref{eq:components}. For the split ring $A=k\oplus V$, the map $L_A$ is injective on $N$ in every characteristic.
\end{theorem}

\begin{proof}
The relations~\eqref{eq:ds} make $d(u,v)$ biadditive on $V\times V$ and give $d(au,v)=d(u,av)$ by expanding $d(u,av)$ and using $vu=0$. Hence $2d(u,au)=0$ by skew symmetry. If $2$ is invertible, replacing $a$ by $a/2$ gives $d(u,au)=0$. In characteristic two,
\begin{equation*}
 0=d(u,1)+d(u,1)=d(u,2-u)=d(u,u)\,.
\end{equation*}
Thus~\eqref{eq:tensor} is well defined and onto. In the tensor quotient, polarizing $(u+v)\otimes(u+v)$ kills $u\otimes v+v\otimes u$. When $2$ is invertible, taking $v=(a/2)u$ kills $a(u\otimes u)$. This gives the exterior square, and $\lambda$ is inverse to the symbol map.

Suppose now that $k$ has characteristic two. The kernel of $T_k(V)\to\bigwedge_k^2 V$ is generated by the classes of $a(v\otimes v)$, since these generate the full $k$-span of the diagonals. They are additive in $v$ by polarization, vanish for $a$ a square and satisfy the indicated balance law for $D_k$. More explicitly, the cross term $a(u\otimes v+v\otimes u)$ vanishes by polarizing the pair $au,v$. This gives a surjection from $D_k\otimes_k V$ onto that kernel.

To see that no further relation is imposed by the symbols, choose a basis $(e_i)$ of $V$. Write an element of $D_k\otimes_k V$ as a finite sum $\sum_i\bar a_i\otimes e_i$. Project onto the $i$th coordinate, sending $e_i$ to $\varepsilon$ in $C=k[\varepsilon]/(\varepsilon^2)$. Applying $L_C$ to the projected symbol gives
\begin{equation}\label{eq:line}
 L_C\bigl(d(\varepsilon,a_i\varepsilon)\bigr)
 =\varepsilon\,\mathrm d\varepsilon\wedge\mathrm d a_i\,.
\end{equation}
Here $\Omega^1_C=(C\otimes_k\Omega^1_k)\oplus C\,\mathrm d\varepsilon$, because $\mathrm d(\varepsilon^2)$ imposes no relation. The form vanishes exactly when $\mathrm d a_i=0$, or equivalently $a_i\in k^2$ by~\cite[Tag 031W]{Stacks} applied over $\F_2$. This proves injectivity of the composite $D_k\otimes_k V\to T_k(V)\to H$. Since $\lambda$ detects the exterior quotient, both~\eqref{eq:tensor} and~\eqref{eq:diagonal} follow.

Finally, if $z\in N$ satisfies $L_A(z)=0$, the mixed component puts $z$ in $H$ by Lemma~\ref{lem:reduction}. The exterior component gives $\lambda(z)=0$. In characteristic two the coordinate test~\eqref{eq:line} detects every remaining class. Hence $z=0$.
\end{proof}

For imperfect $k$ of characteristic two,~\eqref{eq:diagonal} has no section natural in $V$ for all $k$-linear maps, even for fixed $k$. Indeed, a natural section would have to lift $e_1\wedge e_2$ to $d(e_1,e_2)$, since the two coordinate projections kill this lift and detect any diagonal correction. Now send $e_1,e_2$ to $\varepsilon,t\varepsilon$ on a single line, with $t\notin k^2$. The exterior class becomes zero, whereas~\eqref{eq:line} detects $d(\varepsilon,t\varepsilon)$. Taking $k=\F_2(t)$ gives the killed class in the introduction. The surviving class $d(\varepsilon,t)$ is detected by the mixed component of~\eqref{eq:components}.

\begin{corollary}\label{cor:wedge}
If $2$ is invertible in $k$ or $k$ is perfect of characteristic two, there is a natural isomorphism
\begin{equation}\label{eq:wedge}
 \bigwedge\nolimits_k^2 V\xrightarrow{\ \sim\ }\ker\rho_2(k\oplus V)\,,\qquad
 u\wedge v\longmapsto d(u,v)\,.
\end{equation}
If also $\Omega^1_k=0$, then comparison is the projection
\begin{equation}\label{eq:split}
 K_2(k\oplus V)\cong K_2(k)\oplus\bigwedge\nolimits_k^2 V
 \longrightarrow K_2(k)\cong\Kd_2(k\oplus V)\,.
\end{equation}
In particular, this holds for $k=\Q$ and for every perfect field of positive characteristic.
\end{corollary}

\begin{proof}
In characteristic two perfectness gives $D_k=0$. Apply Theorem~\ref{thm:tensor} and then~\eqref{eq:field}. When the differentials vanish we have $N=H$, and the section of the augmentation supplies the constant summand. The differentials vanish for $\Q$ by localization and for a perfect field of positive characteristic because every element is a $p$th power.
\end{proof}

In~\eqref{eq:split} the relative symbol $d(u,a+v)$ has coordinate $u\wedge v$ for $a\in k$ and $u,v\in V$, by~\eqref{eq:components}. For a finite field $k=\F_q$, Quillen's computation gives $K_2(k)=0$~\cite{Qui}. Counting the basis wedges now proves the finite-field assertion of Theorem~\ref{thm:main}. The other assertions follow from Proposition~\ref{prop:comp}, Theorem~\ref{thm:field} and Proposition~\ref{prop:rel}.

\subsection{The line generated by \texorpdfstring{$p$}{p}}

Let $k$ have characteristic $p>0$ and put $e=p\cdot1_A\in V$. Since $V^2=0$, the only remaining case is $e\ne0$, when $A$ has characteristic $p^2$. The line $ke$ behaves differently at odd primes and at two. For related calculations in ordinary $K$-theory see~\cite[\S\S12--13]{DS} and, for quotients of certain $p$-adic orders at odd primes,~\cite[Prop.~3.26]{Mor}.

\begin{theorem}\label{thm:mixed}
Assume $e\ne0$. If $p$ is odd, the symbol induces an isomorphism
\begin{equation}\label{eq:odd}
 \bigwedge\nolimits_k^2(V/ke)\xrightarrow{\ \sim\ } H\,,
 \qquad \bar u\wedge\bar v\longmapsto d(u,v)\,.
\end{equation}
If $p=2$, the corresponding isomorphism is
\begin{equation}\label{eq:even}
 T_e(V):=\frac{\operatorname{Sym}^2_k V}
 {\langle v\odot v-v\odot e\mid v\in V\rangle_{\F_2}}
 \xrightarrow{\ \sim\ }H\,,\qquad [u\odot v]\longmapsto d(u,v)\,,
\end{equation}
where $\odot$ denotes the symmetric product. In particular, if $\dim_k V=r<\infty$ and $p=2$, choosing a basis starting with $e$ gives
\begin{equation}\label{eq:as}
 H\cong k/\wp(k)\oplus (k,+)^{\binom r2}\,,\qquad \wp(a)=a^2-a\,.
\end{equation}
\end{theorem}

\begin{proof}
The pairing on $V$ remains balanced since a scalar can be lifted arbitrarily in the product relation. Iterating the sum relation gives
\begin{equation*}
 0=n\,d(u,1)=d\bigl(u,n-\tbinom n2 u\bigr)
 \qquad(n\ge1)\,,
\end{equation*}
using $u^2=0$. At $n=p$ this yields $d(u,e)=0$ for odd $p$ and $d(u,e)=d(u,u)$ for $p=2$. In the odd case, skew symmetry and balance give $d(u,au)=0$ as before. The resulting surjection in~\eqref{eq:odd} has a left inverse by reduction to $A/pA$. Indeed, $pA=ke$ and $A/pA$ has a coefficient field by formal smoothness. Apply~\eqref{eq:wedge} there.

Now let $p=2$. Biadditivity gives $2d(u,v)=0$ on $V$, so the pairing is symmetric. The diagonal relation above gives the surjection in~\eqref{eq:even}. We first prove injectivity for perfect $k$.

\paragraph{Perfect residue fields.}
For $a\in k$ write $\tau(a)$ for the square in $A$ of any lift of $\sqrt a$. This is well defined since $2V=V^2=0$. These representatives are multiplicative, and squaring a sum of lifts gives
\begin{equation}\label{eq:carry}
 \tau(a)+\tau(b)=\tau(a+b)+\sqrt{ab}\,e\,.
\end{equation}
Every element has a unique expression $\tau(a)+v$. Use Proposition~\ref{prop:rel} to work in the relative group. Define
\begin{equation*}
 d(u,\tau(a)+v)\longmapsto [u\odot v]\in T_e(V)\qquad(u,v\in V)
\end{equation*}
and use skew symmetry in the reversed order. For the sum relation with fixed $u\in V$ and second entries $\tau(a)+v,\tau(b)+w$, the correction in the symmetric product is
\begin{equation*}
 u\odot(\sqrt{ab}\,e-ab\,u)\,.
\end{equation*}
It vanishes by the defining relation for $\sqrt{ab}\,u$. If both second entries lie in $V$, the relation is just additivity. Cyclically arrange the product relation to have $u$ first. Multiplicativity of the representatives gives $u\odot(aw+bv)=(au)\odot w+(bu)\odot v$. Thus the map is well defined and is a left inverse on $H$.

\paragraph{Passage to the perfect closure.}
For an arbitrary field of characteristic two we need to know what happens to $T_e$ under passage to the perfect closure. Fix a basis $e,e_i$ of $V$. The diagonal relation for a sum is the sum of the corresponding relations, so it suffices to impose the relations on multiples of individual basis vectors. The $e\odot e$ coordinate becomes $k/\wp(k)$. For each $i$, the two coefficients $(a,b)$ of $e_i\odot e_i,e\odot e_i$ are taken modulo $(c^2,c)$ for $c\in k$. Their quotient is the additive group of $k$ via $(a,b)\mapsto a+b^2$. The other off-diagonal coefficients are free. This proves the asserted coordinate description of $T_e(V)$, with finite support for an infinite basis. In particular
\begin{equation*}
 T_e(V)\longrightarrow T_{1\otimes e}(K\otimes_k V)
\end{equation*}
is injective as a map of additive groups for $K=k^{\mathrm{perf}}$, where the symmetric square on the right is formed over $K$. The only point to check is $k\cap\wp(K)=\wp(k)$, which holds since $X^2-X-a$ is separable and $K/k$ is purely inseparable.

To realize this field extension on rings, choose a $2$-basis $(t_i)$ of $k$ over $k^2$ and lifts $\tilde t_i\in A$. Adjoin variables $X_i$ subject to $X_i^2=\tilde t_i$. The square-free monomials form a free module basis. Modulo the extended ideal they map to the corresponding products of $\sqrt{t_i}$ in $k^{1/2}$. These form a $k$-basis, since Frobenius carries them to a $k^2$-basis of $k$ by the definition of a $2$-basis~\cite[Tag 07P2]{Stacks}. Thus the quotient is $k^{1/2}$. Repeat over each successive field and take the filtered union. The resulting $A$-algebra $A'$ is flat, being a filtered colimit of free extensions. It is local since $VA'$ is square-zero and $A'/VA'=K$. Flatness gives
\begin{equation*}
 VA'\cong A'\otimes_A V\cong K\otimes_k V\,,
 \qquad 2\cdot1_{A'}\longleftrightarrow 1\otimes e\ne0\,.
\end{equation*}
The composite $T_e(V)\to H\to K_2(A')$ factors through the injection just proved and the symbol isomorphism onto the comparison kernel for $A'$. Hence the composite is injective. This proves~\eqref{eq:even} without requiring any injectivity assertion for $K_2(A)\to K_2(A')$.
\end{proof}

\subsection{Finite rings and the smallest examples}

Over a finite field the differential term vanishes. In characteristic four, the symbols with both arguments on the distinguished line contribute a group of order two regardless of the degree of the residue field over $\F_2$.

\begin{corollary}\label{cor:finite}
Let $A$ be a finite commutative local ring with square-zero maximal ideal $V$, residue field $k=\F_q$ of characteristic $p$, and $\dim_k V=r$. Then $\Kd_2(A)=0$, and the additive group $K_2(A)$ is given by
\begin{equation*}
 \begin{array}{c|c}
  \text{characteristic of }A & K_2(A)\\ \hline
  p & (k,+)^{\binom r2}\\[2pt]
  p^2,\ p\text{ odd} & (k,+)^{\binom{r-1}2}\\[2pt]
  4 & \F_2\oplus(k,+)^{\binom r2}
 \end{array}
\end{equation*}
\end{corollary}

\begin{proof}
Both $K_2(k)$ and $\Omega^1_k$ vanish, so~\eqref{eq:rest} gives $\Kd_2(A)=0$. The equal-characteristic case follows from~\eqref{eq:split} and a coefficient field. For the other two rows use Theorem~\ref{thm:mixed}. Over a finite field of characteristic two, $\wp$ is additive with two-element kernel, so its cokernel has order two as well.
\end{proof}

For example, the two rings
\begin{equation*}
 \F_2[x,y,z]/(x,y,z)^2\,,\qquad
 (\Z/4)[x,y]/(2x,2y,x^2,xy,y^2)
\end{equation*}
both have sixteen elements and a three-dimensional maximal ideal over $\F_2$. Their comparison kernels have orders eight and sixteen, respectively. In the second ring the extra factor is generated by the class of $e\odot e$. Over a larger residue field its coefficient matters. For instance $1\in\wp(\F_4)$, so $d(2,2)$ vanishes for every ring in the last row of the table with $k=\F_4$, even though $k/\wp(k)$ is nonzero.

In the split finite-field family the kernel is nonzero exactly for $r\ge2$. The cardinality $q^{1+r}$ is then at least eight, with equality for $\F_2[x,y]/(x,y)^2$. Among all finite commutative local rings with identity, $\Z/4$ is the unique smallest example of failure on $K_2$. Rings of order two or three are fields. A ring of order four has characteristic four, in which case it is $\Z/4$, or is a two-dimensional $\F_2$-algebra. In the latter case a nonscalar element generates the algebra, so locality leaves just $\F_4$ and $\F_2[\varepsilon]/(\varepsilon^2)$. Both have trivial $K_2$.

\section{Failure of localization}\label{sec:localization}

The comparison maps are surjective in degree two and invertible in degree one. The ordinary boundary descends through comparison precisely when it vanishes on the comparison kernel. The next lemma identifies the subgroup that obstructs descent.

\begin{lemma}\label{lem:defect}
Suppose exact functors $\A\to\C\to\mathcal B$ of small stable $\infty$-categories give an exact sequence
\begin{equation*}
 K_2(\C)\longrightarrow K_2(\mathcal B)\xrightarrow{\ \partial\ }K_1(\A)
 \longrightarrow K_1(\C)\,.
\end{equation*}
Put $J=\ker\rho_2(\mathcal B)$ and $P=\ker(\Kd_1(\A)\to\Kd_1(\C))$. There is a short exact sequence
\begin{equation}\label{eq:defect}
 0\longrightarrow \rho_1\partial J\longrightarrow P
 \longrightarrow \coker\bigl(\Kd_2(\C)\to\Kd_2(\mathcal B)\bigr)\longrightarrow0\,.
\end{equation}
\end{lemma}

\begin{proof}
Via $\rho_1\partial$, Theorem~\ref{thm:kernel} identifies $P$ with $K_2(\mathcal B)$ modulo the image of $K_2(\C)$. Sending $\rho_1\partial z$ to the coset of $\rho_2z$ gives the indicated epimorphism. If $\rho_2z$ comes from $\Kd_2(\C)$, lift the source class to $K_2(\C)$ by the same theorem. Subtracting its image from $z$ leaves an element of $J$ with the same boundary.
\end{proof}

The subgroup on the left measures the obstruction to descending the ordinary boundary. Even if this subgroup is nonzero, one could still ask whether a different homomorphism makes both middle terms exact. Such a homomorphism would identify the quotient on the right with $P$. In rank at least two we will find a finite quotient and an infinite $P$.

\subsection{The integral and rational groups}

Keep $p,O,L,B,R,\A$ from Theorem~\ref{thm:loc}. Put $L_\Q=\Q\otimes_O L$ and
\begin{equation*}
 M=\bigwedge\nolimits_O^2L\,,\qquad
 M_\Q=\bigwedge\nolimits_\Q^2 L_\Q\,,\qquad
 W=M_\Q/M\cong M\otimes_O(\Q/O)\,.
\end{equation*}
The ring $O$ is a localization of $\Z$, so $\Omega^1_O=0$. By Lemma~\ref{lem:reduction} and Corollary~\ref{cor:heart}, comparison for $B$ and $R$ identifies with projection to the first summand in
\begin{equation}\label{eq:projection}
 \begin{aligned}
 K_2(B)&=K_2(O)\oplus K_2(B,L)\,,\\
 K_2(R)&=K_2(\Q)\oplus K_2(R,L_\Q)\,.
 \end{aligned}
\end{equation}
Both augmentations are split, so here the relative groups are the augmentation kernels.

\begin{lemma}\label{lem:symbol}
Under~\eqref{eq:wedge}, $K_2(R,L_\Q)=M_\Q$. The integral relative group fits into a natural exact sequence
\begin{equation}\label{eq:lattice}
 0\longrightarrow L/2L\xrightarrow{\ \bar u\mapsto d(u,u)\ }
 K_2(B,L)\xrightarrow{\ d(u,v)\mapsto u\wedge v\ } M\longrightarrow0\,.
\end{equation}
Its map to the rational relative group is the last surjection followed by $M\hookrightarrow M_\Q$.
\end{lemma}

\begin{proof}
The symbols with both entries in $L$ generate $K_2(B,L)$ by Lemma~\ref{lem:reduction}. Lemma~\ref{lem:detect} supplies the map to $M$, and~\eqref{eq:wedge} identifies its rationalization on each symbol. Fix a basis $x_1,\ldots,x_r$ of $L$. For $u=\sum a_i x_i$ and $v=\sum b_i x_i$, biadditivity, balance and skew symmetry give
\begin{equation*}
 d(u,v)=\sum_{i<j} d\bigl(x_i,(a_i b_j-a_j b_i)x_j\bigr)
       +\sum_i d(x_i,a_i b_i x_i)\,.
\end{equation*}
The first sum gives a section by sending $c(x_i\wedge x_j)$ to $d(x_i,cx_j)$ for $i<j$. Each diagonal term is killed by two, so its coefficient matters only modulo $2O$. For odd $p$ it vanishes. For $p=2$ the residue classes are $0,1$, and the diagonals are generated by $d(x_i,x_i)$. The map $u\mapsto d(u,u)$ is additive since the two cross terms cancel.

For $p=2$ and a linear form $\ell\colon L/2L\to\F_2$, the ring map
\begin{equation*}
 B\longrightarrow\Z/4\,,\qquad a+u\longmapsto (a\bmod 4)+2\ell(\bar u)
\end{equation*}
sends $d(u,u)$ to $\ell(\bar u)d(2,2)$. By the calculation at the start of Section~\ref{sec:square}, the symbol $d(2,2)$ generates $\Z/2$. All linear forms together detect $L/2L$, proving injectivity.
\end{proof}

\subsection{The quotient at each diagram shape}

We must verify that inverting $p$ gives the required Verdier quotient for coherent diagrams, including essential surjectivity before idempotent completion. For a finite direct category~$I$, set
\begin{equation*}
 T_B=h\Fun(NI,\Perf B)\,,\qquad T_R=h\Fun(NI,\Perf R)\,,\qquad
 T_{\A}=h\Fun(NI,\A)\,.
\end{equation*}

\begin{proposition}\label{prop:quotient}
Extension of scalars $F\colon T_B\to T_R$ has full thick kernel $T_{\A}$ and induces an equivalence $T_B/T_{\A}\simeq T_R$.
\end{proposition}

\begin{proof}
Vanishing is detected pointwise, which identifies the kernel. For all $X,Y\in T_B$ there is an isomorphism
\begin{equation}\label{eq:hom}
  \Hom_{T_B}(X,Y)[1/p]\xrightarrow{\ \sim\ }\Hom_{T_R}(FX,FY)\,.
\end{equation}
For $X=i_!B[n]$ this follows from~\eqref{eq:generators} and flatness of $R$ over~$B$. The general case follows by the same finite generation argument as in Proposition~\ref{prop:comp}, using exactness of localization on the long exact sequences of morphisms.

In the Verdier quotient, $p\id_X$ is invertible for every $X$, since its cone belongs to~$T_{\A}$. Conversely, the category obtained by inverting $p$ on the morphism groups embeds fully faithfully into $T_R$ by~\eqref{eq:hom}. Thus every morphism whose cone belongs to $T_{\A}$ is already invertible there. The two localizations agree by their universal properties.

The essential image contains the $i_!R$ and is closed under finite sums and shifts. Every map between objects in the image has the form $p^{-m}Ff$ up to isomorphism, and has cone isomorphic to $F(\operatorname{cone} f)$ because $p^m$ is invertible over~$R$. As $R$ is local, the $i_!R$ generate $T_R$ by these operations alone. This proves essential surjectivity.
\end{proof}

\subsection{The missing boundary}

\begin{proof}[Proof of Theorem~\ref{thm:loc}]
Inclusion and extension of scalars commute with restriction of diagrams. Proposition~\ref{prop:quotient} therefore proves exactness of the sequence of triangulated derivators in the sense of~\cite[\S5]{Mal}.

The discrete valuation ring $O$ has the exact sequence~\cite[V, Cor.~6.6.2]{Wei}
\begin{equation}\label{eq:dvr}
 0\longrightarrow K_2(O)\longrightarrow K_2(\Q)
 \longrightarrow \F_p^\times\longrightarrow 0\,.
\end{equation}
By~\eqref{eq:projection} this computes the map on derivator groups in degree two. In ordinary $K$-theory the split augmentations and Lemma~\ref{lem:symbol} give
\begin{equation}\label{eq:coker}
 \coker\bigl(K_2(B)\to K_2(R)\bigr)\cong\F_p^\times\oplus W\,.
\end{equation}

The subcategory~$\A$ is closed under retracts. For the one-point shape Proposition~\ref{prop:quotient} gives an exact sequence of small idempotent-complete stable $\infty$-categories by~\cite[Prop.~5.15]{BGT}. Localization for nonconnective $K$-theory, which agrees with connective $K$-theory in positive degrees~\cite[Thm.~9.8 and Rem.~9.33]{BGT}, gives
\begin{equation}\label{eq:ordinary}
 K_2(B)\longrightarrow K_2(R)\xrightarrow{\ \partial\ }K_1(\A)
 \longrightarrow K_1(B)\longrightarrow K_1(R)\,.
\end{equation}
The determinant identifies the last map with $B^\times\hookrightarrow R^\times$ since both rings are commutative local rings. Thus $\rho_1\partial$ identifies~\eqref{eq:coker} with all of $\Kd_1(\A)$, whose map to $\Kd_1(B)$ is zero. In~\eqref{eq:defect} the subgroup $\rho_1\partial J$ is precisely the image of $M_\Q$, hence is $W$.

Any $\delta$ in~\eqref{eq:four} vanishing on the image from $B$ factors through $\F_p^\times$. Its projection to $W$ is zero since $W$ is $p$-primary. If $\delta$ gives exactness at $\Kd_2(R)$, it embeds this quotient and thus has image exactly the finite summand. Conversely, the quotient in~\eqref{eq:dvr} followed by inclusion of the finite summand gives such a map. Consequently, a homomorphism making~\eqref{eq:four} exact at both middle terms exists precisely when $W=0$, equivalently when $r\le1$.
\end{proof}

\subsection{Cyclic modules with support}

Fix a basis $x_1,\dots,x_r$ of $L$. The quotient $W$ has one copy of $\Q/O$ for each $x_i\wedge x_j$ with $i<j$. We give a representative for each of the successive cyclic generators. Write $[P,\times s]$ for the $K_1$-class of multiplication by a unit $s$ on a perfect module $P$ with support.

\begin{proposition}\label{prop:witness}
For $u,v\in L$ and $m\ge1$, set
\begin{equation}\label{eq:witness}
 \xi_m(u,v)=[B/(p^m-v),\times(1+u)]\in K_1(\A)\,.
\end{equation}
With one sign determined by the boundary convention,
\begin{equation}\label{eq:boundary}
 \partial\,d(u,v/p^m)=\pm\xi_m(u,v)\,.
\end{equation}
For $i<j$ the class $\xi_m(x_i,x_j)$ has order $p^m$ and $p\xi_{m+1}(x_i,x_j)=\xi_m(x_i,x_j)$. As $m\ge1$ and $i<j$ vary, the classes $\rho_1\xi_m(x_i,x_j)$ generate the entire summand $W$.
\end{proposition}

\begin{proof}
The factorization $(p^m-v)(p^m+v)=p^{2m}$ and freeness of $B$ over $O$ show that $p^m-v$ is a non-zero-divisor and the quotient is killed by $p^{2m}$. Thus it belongs to~$\A$. Put $s=1+u$. Since $uv=0$, the sum relation in the first variable, $d(1,v/p^m)=0$ and the unit formula~\cite[III, Def.~5.11]{Wei} give
\begin{equation*}
 d(u,v/p^m)=d(s,v/p^m)=\{s,1-v/p^m\}
 =\{s,p^m-v\}-\{s,p^m\}\,.
\end{equation*}
The last symbol already comes from the augmentation kernel for $\Q\oplus\Q u$, since $\{1,p^m\}=0$. This kernel is zero by~\eqref{eq:split}, since the ideal has dimension at most one. This removes the second term.

To evaluate the remaining boundary, invert $T$ in the regular ring $D=\Z[U,U^{-1},T]$. Regularity identifies perfect complexes with the bounded derived category of finitely generated modules over both $D$ and $D[1/T]$. On the kernels of localization this gives
\begin{equation*}
 \Perf_{V(T)}(D)\simeq D^b_{V(T)}(\mathrm{mod}_{\mathrm{fg}}D)\,,
\end{equation*}
where the subscript specifies support of the homology. These equivalences identify the localization sequences for $K$- and $G$-theory, including their boundary maps. Under d\'evissage the pushforward from $D/(T)$ identifies its $K$-groups with the groups with support. The boundary of $[T]$ is represented up to sign by the cone of $T\colon D\to D$, hence by $D/(T)$. The product of unit classes and the projection formula give
\begin{equation*}
 \partial\{U,T\}=\pm[D/(T),\times U]
\end{equation*}
in the group with support on $T=0$~\cite[IV, Example~1.10.1 and V, Example~3.5.3, (6.1.1), Example~6.1.2]{Wei}. Derived base change along $U\mapsto s$, $T\mapsto p^m-v$ sends perfect complexes with this support into $\A$ since $p^m-v$ becomes a unit in $R$. The two-term resolution of $D/(T)$ remains a resolution and multiplication by $U$ becomes multiplication by $s$. Naturality of the boundary gives~\eqref{eq:boundary} with the same sign for all $u,v,m$.

Under~\eqref{eq:coker} the ordinary class giving this boundary has relative coordinate $p^{-m}(u\wedge v)+M$. For basis pairs this gives the stated orders and transition relations, since $\partial$ identifies the cokernel with $K_1(\A)$. The cosets $p^{-m}+O$ generate $\Q/O$ because every denominator prime to $p$ is invertible modulo $p^m$. Comparison is an isomorphism in degree one, so these classes generate $W$ after comparison as well.
\end{proof}

For $p=2$ and $r=2$, take $x=x_1$ and $y=x_2$. Multiplication by $1+x$ on $B/(2-y)$ defines a nonzero class of order two in $\Kd_1(\A)$. The map out of this group is zero, while the map $\Kd_2(B)\to\Kd_2(R)$ is an isomorphism. The sphere for $d(x,y/2)$ accounts for the missing boundary.

\end{document}